\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}
\title[Six segments in space]{The convex hull of six connected segments in space}
\begin{abstract}
A connected system of six segments in three-space has hull volume
at most twice the cube of the root mean square of the lengths.
Equality is attained by six unit steps of a polygonal helix, after
scaling. For prescribed lengths we prove Gori's conjecture whenever
their product is at least $107/108$ of the sixth power of their
root mean square. The proof retains the widths in successive
projections to detect incompatible orientations. A finite sign
calculation and a bound for alternating trilinear forms give a
uniform gap for every branching tree and every path of mixed signs.
\end{abstract}
\maketitle

\section{Introduction}

Let $l_0,\ldots,l_5>0$ and put
\[
 R=\left(\frac16\sum_{i=0}^5 l_i^2\right)^{1/2},
 \qquad P=\prod_{i=0}^5 l_i .
\]
We are free to translate and rotate six segments of these lengths
in $\R^3$, subject only to connectedness of their union.
Write $V$ for the volume of the convex hull. A convex polygonal
arc in the sense used here has the same weak orientation on every
four vertices in their order along the arc, with some nonzero
orientation. Reflection allows the positive convention.

\begin{theorem}\label{main}
Every such system satisfies $V\le 2R^3$. For six equal lengths
the bound is attained. If
\begin{equation}\label{range}
 P\ge \frac{107}{108}R^6 ,
\end{equation}
some maximizing system for the prescribed lengths is an injective
convex polygonal arc.
\end{theorem}

Gori \cite[Conjecture 1.9]{G} asks for the last assertion without
a restriction on the lengths, in any dimension and for any number
of segments. See also \cite[Section II.4]{K}. For $d+2$
segments in dimension $d$, signing and ordering arbitrary directions
suffices \cite{A}. Six segments in three dimensions are the first
case where that method can fail. In particular the six lines from
the opposite vertices of a regular icosahedron suggest the difficulty.
Bounding the hull by the sum of absolute determinants alone loses
information about the placement of the segments.

Indeed, let $\phi=(1+\sqrt5)/2$ and take the unit directions obtained
by normalizing
\[
 (0,\pm1,\phi),\quad(\pm1,\phi,0),\quad(\phi,0,\pm1).
\]
The twenty absolute determinants have two values, each ten times.
Their sum is
$10(2\phi+2\phi^2)/(1+\phi^2)^{3/2}>12$ by direct expansion.
Gori's general bound divides this sum by six. Our argument improves
the bound by following the directions in an actual tree.

The improvement has a quantitative form. Set $\eta=\sqrt{107/108}$.
A tree with any branch point satisfies $V\le 2\eta R^3$. The same
estimate applies to a path whose increasing triples of directed
edges have determinants of both signs. We prove these assertions
before constructing the optimizing arc. The finite parts of the proof
are given explicitly in Section~\ref{finite}.

\section{From connected segments to widths}

\begin{lemma}\label{tree}
With fixed lengths and directions, one can arrange the segments
as the edges of an abstract tree joined at endpoints without
decreasing $V$.
\end{lemma}
\begin{proof}
Choose a spanning tree in the intersection graph of the segments.
For each adjacency in this tree choose a meeting point, and mark its
parameter on each of the two segments. Once a root segment is placed,
all other positions are determined recursively by the marks.
Varying a single mark translates one side of the cut by a multiple
of a fixed vector and leaves the other side fixed, up to translation
of the whole system.

The volume of the convex hull of the endpoints is convex in this
parameter. To see this, project perpendicular to the translation.
The projected hull stays fixed. Over each point of it the allowed
convex combinations of projected endpoints are fixed as well.
The upper height is a maximum of affine functions of the parameter
and the lower height a minimum. Integrate their difference.
Thus each mark can be moved to an endpoint without decreasing
volume. Attaching each new segment by just its marked endpoint
gives the claimed abstract tree, even if other coincidences occur.
\end{proof}

For vectors $a_i$ along the edges put
$D_{ijk}=\det(a_i,a_j,a_k)$. The following rules apply to any
leaf removal order. We use generic directions first, so that all
triples are independent. All estimates involving only fixed trees
and volumes extend by continuity.

\begin{lemma}\label{width}
Remove a leaf edge $k$ of a spatial tree. The increase in six
times volume when it is restored is at most $2l_k$ times the
area of the orthogonal projection of the remaining hull onto
$a_k^\perp$. In this projected tree remove leaf edges $j$ one at
a time. For each removal the contribution to that area multiplied
by $2l_k$ is bounded by
\begin{equation}\label{line}
 \left|\sum_{i\in B}\epsilon_i D_{ijk}\right|,
\end{equation}
where $B$ is a simple path in the tree still left after removing
$j$, and $\epsilon_i$ orients the edges along that path.
\end{lemma}
\begin{proof}
If $p$ belongs to a convex polytope $K$ in dimension $m$, adjoining
$p+v$ adds at most $\|v\|/m$ times the $(m-1)$-volume of the
projection of $K$ perpendicular to $v$. For a full-dimensional
polytope sum the pyramids over visible facets. For outer unit
normal $\nu$ the height is at most $(v\cdot\nu)_+$.
The facets facing $v$ project with disjoint interiors and cover
the projection up to sets of measure zero. Approximation gives the
lower-dimensional case. Apply this first with $m=3$ and then with
$m=2$ in the projected plane.

The remaining planar width is realized by two projected vertices.
Their difference is the sum along the unique abstract path joining
them. Multiplication by $l_k$ and the projected length of edge $j$
converts the scalar width to \eqref{line} by the scalar triple
product.
\end{proof}

Each triple occurs in exactly one available group of terms before
the restriction to $B$. Its first removed spatial edge determines
$k$, and the earlier planar removal of its two remaining edges
determines $j$. The planar removal order is chosen afresh for each
$k$. Bounding every group by its absolute sum gives
$6V\le\sum_{i<j<k}|D_{ijk}|$.

For a branching tree retain three edges incident to one vertex.
Remove two other edges as successive spatial leaves while preserving
this tripod. This is possible by pruning from the outside.
After each of these two removals, choose the first planar leaf
outside the tripod. The tree then remaining still contains the
tripod. No simple path covers it, so at least one term is absent
in each of two disjoint groups. Thus $6V$ is bounded by a sum of
eighteen absolute determinants.

For a path orient all edges forward and label them $0,\ldots,5$
in order. After any spatial and planar end removals the remaining
indices form an interval. For fixed $j,k$ the order of $i,j,k$
relative to increasing order is constant as $i$ runs over this
interval. The path in \eqref{line} traverses all its edges in the
same sense. Hence the group is bounded by the larger of the positive
mass and the absolute negative mass of its increasing determinants.
In particular, if two terms have opposite signs, at least one of
those two terms may be omitted in an upper bound by absolute values.
Two mixed groups in one removal scheme again leave at most eighteen
terms.

\section{Trilinear estimates}

Let $A$ have columns $a_i$. For a three-form $F$ on $\R^6$ with
increasing coefficients $c_I$ put
\[
 \|F\|_*=\max_{u,v,w\ {\rm orthonormal}}|F(u,v,w)|.
\]
Evaluating on the rows of $A$ gives
\begin{equation}\label{bound}
 \left|\sum_I c_I D_I\right|
 \le \sqrt{\det(AA^t)}\,\|F\|_*
 \le (2R^2)^{3/2}\|F\|_* .
\end{equation}
The first inequality follows by orthogonalizing the rows and the
second by the trace bound. Rank deficiency is immediate.

\begin{lemma}\label{eighteen}
If eighteen coefficients are signs and the other two vanish, then
$\|F\|_*^2\le 107/6$.
\end{lemma}
\begin{proof}
In the space of twenty coefficients, let $z$ be the unit vector
of minors of an orthonormal triple of rows. Its norm follows from
Cauchy--Binet. The squared distance from $c$ to the line spanned by
$z$ is $18-\langle c,z\rangle^2$. We show that this distance squared
exceeds $1/6$.

Choose an index $i$ lying in at most one omitted triple. Among
the remaining five indices choose four avoiding the simultaneous
presence of the two partners of $i$ in that omitted triple, if any.
All six coefficients $c_{ijk}$ on these four indices, with $i$
placed first by antisymmetry, are signs. On the same coordinates
every multiple of $z$ satisfies
\[
 y_{12}y_{34}-y_{13}y_{24}+y_{14}y_{23}=0,
\]
where the four indices have been relabelled. This is the planar
minor identity after quotienting out the column at $i$.

Group the six entries as $p=(y_{12},y_{13},y_{14})$ and
$q=(y_{34},-y_{24},y_{23})$. Under the orthogonal change to
$(p+q,p-q)/\sqrt2$ the equation becomes equality of the two norms.
For the six signs the squared norms are $4,2$ or $6,0$ in some
order. By the reverse triangle inequality the squared distance to
the equal-norm locus is at least
$(2-\sqrt2)^2/2=3-2\sqrt2>1/6$. Restricting to these coordinates
can only decrease distance.
\end{proof}

For the remaining estimates define a symmetric matrix by
\[
 G_{ij}=\sum_{k<l}c_{ikl}c_{jkl},
\]
using alternating extension and zero coefficients for repeated
indices. For an orthonormal triple $u,v,w$, Cauchy--Schwarz applied
to $F(u,v,w)$ as a pairing with the unit bivector $v\wedge w$
gives $|F(u,v,w)|^2\le u^tGu$. We may choose $u$ to be any unit
vector in the three-space of the triple by changing its orthonormal
basis. Consequently, if $G$ is bounded above by $bI$ on a
four-dimensional subspace of $\R^6$, then $\|F\|_*^2\le b$.
Indeed the two subspaces must intersect nontrivially.

For all twenty increasing coefficients equal to one, $G$ is
circulant with first row $(10,6,0,-2,0,6)$. Cyclic shift preserves
the form since moving one entry of a triple past the other two
has positive sign. The eigenvalues are
$10+12\cos(k\pi/3)-2(-1)^k$ for $0\le k<6$, namely
$20,18,2,0,2,18$. Thus $\|F\|_*^2\le18$.

\section{Five choices of end removals}\label{finite}

Index the twenty increasing triples lexicographically starting with
index zero. Reflect the ambient space if needed so the last
determinant is positive, and record negative determinants by a
binary integer $x$ with bit $i$ of weight $2^i$. We do not impose
any realizability restrictions on these nineteen bits.

In Table~\ref{plans} an entry $k/w$ removes spatial edge $k$,
then uses the digits of $w$ as successive planar removals in
the resulting projection. Planar removals are temporary. Only the
spatial removal persists into the next column. Groups of size one
are immaterial and are suppressed. For instance, $0/123$ gives
the groups with indices $(0,1,2,3)$, $(4,5,6)$ and $(7,8)$.
Every digit removes an endpoint of the interval then present.
\begin{table}[ht]
\caption{Schemes and cumulative number of surviving words.}\label{plans}
\centering
\begin{tabular}{cccc}
\toprule
First & Second & Third & Survivors\\
\midrule
$0/123$ & $1/23$ & $2/3$ & 8704\\
$5/432$ & $4/32$ & $3/2$ & 608\\
$0/541$ & $1/52$ & $2/5$ & 44\\
$0/125$ & $1/25$ & $5/4$ & 26\\
$0/543$ & $1/23$ & $2/5$ & 23\\
\bottomrule
\end{tabular}
\end{table}

Discard a word if any one scheme has two mixed groups. By
Lemma~\ref{width} and Lemma~\ref{eighteen} these words already
give $6V\le(2R^2)^{3/2}\sqrt{107/6}$. The survivors are zero,
the nineteen powers of two from $1$ to $2^{18}$, and
$3,2^{18}-1,2^{19}-1$.

For each nonzero survivor Table~\ref{cert} gives two opposite
signs in the same group. At least one may be omitted. For
each possible omission take $c_I$ equal to the determinant sign
except for a zero in the omitted position. We certify that
$107I-6G$ is positive definite on a coordinate four-space.
The letters $A,B$ refer to coordinates $(0,1,2,4)$ and
$(0,2,3,5)$ respectively. The first letter is for omitting
the first index, the second for omitting the second.
\begin{table}[ht]
\caption{One-term omissions and coordinate certificates.}\label{cert}
\centering
\begin{tabular}{rrrc@{\qquad}rrrc}
\toprule
$x$ & $i$ & $j$ & spaces & $x$ & $i$ & $j$ & spaces\\
\midrule
1&0&1&BB&1024&10&11&BA\\
2&0&1&AA&2048&10&11&BB\\
3&0&2&AA&4096&10&12&AA\\
4&0&2&AB&8192&13&14&AA\\
8&0&3&AB&16384&13&14&AA\\
16&4&5&AA&32768&9&15&AA\\
32&4&5&AA&65536&16&17&BB\\
64&4&6&AA&131072&16&17&AA\\
128&7&8&AA&262143&9&18&AB\\
256&7&8&AA&262144&9&18&AA\\
512&9&15&BA&524287&9&19&AB\\
\bottomrule
\end{tabular}
\end{table}

For reproducibility the full computation is as follows. Loop over
$0\le x<2^{19}$. A group with mask $m$ is mixed precisely when
the bitwise intersection with $x$ is neither zero nor $m$.
Apply the five tests in order. For each surviving nonzero $x$
take the first mixed group in scheme order, breaking ties by
removal order, and its lexicographically first pair of opposite
bits. For either omission form $G$ by the displayed sum and try
the two coordinate lists in order. Accept the first for which
all four leading principal minors of the restricted $107I-6G$
are positive. This is Sylvester's criterion, and only integer
arithmetic is involved. The accompanying program
\texttt{item20\_six.py} regenerates both tables.

For these words the subspace bound gives $\|F\|_*^2\le107/6$.
For zero the circulant calculation gives $18$. Thus all paths
satisfy $V\le2R^3$ and those of mixed signs satisfy the stronger
$V\le2\eta R^3$. The estimates extend by approximation to paths
with zero determinants, since a strictly positive and a strictly
negative determinant both persist under small perturbations.
Branching trees satisfy the stronger bound by the eighteen-term
argument, again by continuity.

\section{The comparison arc}

\begin{proof}[Proof of Theorem~\ref{main}]
The upper bound follows from Lemma~\ref{tree} and the estimates
just proved. For a lower bound take the six unit directions
\[
 b_k=\frac{1}{\sqrt3}\big(\sqrt2\cos(k\pi/3),
       \sqrt2\sin(k\pi/3),1\big),\qquad 0\le k<6 .
\]
Every increasing triple has positive determinant by the cyclic
order on the horizontal circle. The volumes of the resulting
arcs with steps $l_k b_k$ are therefore given by the sum of the
increasing determinants divided by six \cite[Theorem 1.3]{G}.
Indeed the height increases strictly and every affine vertex
determinant expands into a sum of edge determinants from successive
disjoint blocks.

For unit lengths the determinant sum is $12$. To see this,
the cyclic gaps of a triple are positive integers summing to six.
The gap patterns $(1,1,4)$, $(1,2,3)$ and $(2,2,2)$ have multiplicities $6,12,2$
and determinants $1/3,2/3,1$, respectively, by expansion in the
last coordinate. This proves sharpness. Weighting the products
$l_i l_j l_k$ by the unit determinants divided by $12$, each
index has total weight $1/2$ by cyclic symmetry. The weighted
AM--GM inequality gives $6V\ge12\sqrt P$ for this arc.

Under \eqref{range} this is at least $12\eta R^3$.
A maximizer exists by compactness of directions and the finite
tree reduction. If its value is no greater than that of the
comparison arc, we are done. Otherwise a maximizing tree must
be a path whose determinants have one weak sign. Reflect if
necessary. Its positive volume guarantees that its steps span.
The results of Gori \cite[Proposition 4.1]{G} now give the claim.
For completeness, greedy selection of an ordered basis on any
interval gives a functional zero on the steps before the final
pivot and positive at that pivot. Namely extend the basis by
outside steps and vary the final pivot in the ordered determinant.
The functional is nonnegative on the remaining interval steps.
A repeated point would give a positive dependence on an interval,
which is impossible. The block expansion above gives convexity
also in this weak-sign case.
\end{proof}

For example, lengths $1,1,1,1,1,11/10$ satisfy \eqref{range}.
 The
endpoint reduction proves existence of a maximizing tree and
does not classify all maximizing placements.

\medskip
\noindent\textit{Formal verification.}
The file \texttt{Item20Six.lean} verifies the survivor list by
branching on unassigned bits and pruning as soon as two groups
in one scheme contain both signs. It checks the opposite bits,
the integer principal-minor certificates for both omissions,
the uniform first row and two scalar estimates. The interpretation
of the masks and coordinate tables, the geometry, and the passage
from these computations to the theorem are written arguments.

\end{document}